\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Sharp radial decay of power series with bounded coefficients},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}

\theoremstyle{definition}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[Sharp radial decay]{Sharp radial decay of power series with bounded coefficients}
\author{Jon McBee}
\thanks{Independent Researcher, Coracle. ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 13, 2026}
\keywords{power series, bounded coefficients, spectral gap, one-bit quantization, theta function}

\begin{document}

\begin{abstract}
Among series $F(z)=\sum_{j\ge0}u_jz^j$ with $u_0=1$ and $|u_j|\le1$,
the largest value of $\liminf_{r\uparrow1}-(1-r)\log|F(r)|$
is $\pi^2/4$. The only extremizer changes sign at the positive squares.
Consequently the supremal exponential constant for the bias of a
fixed sign sequence is $\pi^2/4$, and the endpoint requires a factor
$\epsilon^{-1/2}$. We also obtain a quantitative estimate on the
initial coefficients of near extremizers. The proof uses Gaussian
moments to recover a gap in a cosine series from discrete radial
data. A family of explicit Fourier tests then recovers the coefficients.
\end{abstract}
\maketitle

\section{The extremal problem}

Write $\mathcal U=\{u=(u_j)_{j\ge0}\in\CC^{\mathbb N_0}: u_0=1,\
|u_j|\le1\}$. For any bounded complex sequence $u$ set
\[
 F_u(z)=\sum_{j\ge0}u_j z^j,\qquad
 \beta(u)=\liminf_{r\uparrow1}-(1-r)\log|F_u(r)|.
\]
Here $0<r<1$ is real and $-\log0=+\infty$. The lower limit measures
decay on a whole terminal interval. The same lower limit results
after multiplication of $F_u$ by any fixed real power of $1-r$.

\begin{theorem}\label{th:main}
Put $A=\pi^2/4$ and $y_j=(-1)^{\lfloor\sqrt j\rfloor}$.
Every $u\in\mathcal U$ satisfies $0\le\beta(u)\le A$, with
$\beta(u)=A$ precisely when $u=y$. More quantitatively, if
$2\sqrt{\beta(u)}\ge\pi-\delta$ for $0<\delta\le1/4$, then
\begin{equation}\label{eq:stab}
             |u_j-y_j|\le C j\sqrt\delta \qquad(j\ge1)
\end{equation}
with an absolute constant $C$. In particular a sign sequence satisfying
this condition agrees with $y$ up to index $c/\sqrt\delta$ for an
absolute $c>0$.
\end{theorem}

G\"unt\"urk \cite{G} studied approximation of a power series by a
single series of signs, including approximation to zero on the radius.
For that case the quantity of interest is the bias
\[
                B_u(\epsilon)=\epsilon F_u(1-\epsilon).
\]
The coefficients are fixed independently of $\epsilon$.
The explicit choice in the remarks of \cite{G} gives
$O(\sqrt\epsilon\,e^{-\pi^2/(24\epsilon)})$.
For $u\in\mathcal U$, the terminal interval bound of Borwein,
Erd\'elyi and K\'os \cite[Theorem~5.1]{BEK} gives an absolute upper
bound on $\beta(u)$ without specifying the sharp constant.
A 2008 seminar summary \cite{VT} recorded the question of the best
exponential constant. The answer in the zero-input case distinguishes
an optimal logarithmic rate from an endpoint estimate.

\begin{corollary}\label{cor:bias}
For fixed sign sequences, or complex coefficients with $|u_0|=1$ and
$|u_j|\le1$, the supremum of the $a$ for which some such sequence
satisfies $B_u(\epsilon)=O(e^{-a/\epsilon})$ as $\epsilon\downarrow0$
is $A$. The supremum is unattained. More precisely,
\begin{equation}\label{eq:bias}
 B_y(\epsilon)\sim 2\sqrt\pi\,e^{\pi^2/8}\,
                       \epsilon^{-1/2}e^{-A/\epsilon}.
\end{equation}
For every $u$ in this class other than a constant phase times $y$,
$\limsup_{\epsilon\downarrow0} \sqrt\epsilon\, e^{A/\epsilon}
 |B_u(\epsilon)|=\infty$.
\end{corollary}

Our argument concerns only the zero-input problem. It gives no
pointwise obstruction at a selected radius and no corresponding
optimum for an arbitrary target series.

\section{Sampling the radial exponent}

For an even smooth function $\eta$ with compact support on $\RR$ write
$h_\eta(v)=\int_\RR \eta(s)e^{isv}\,ds$. For bounded $u$ let $\sigma(u)$
be the supremum of the $\sigma\ge0$ such that
\begin{equation}\label{eq:gap}
                 \sum_{j\ge0}u_j h_\eta(\sqrt j)=0
   \qquad(\eta\in C_c^\infty(-\sigma,\sigma)\text{ even}).
\end{equation}
The sums converge absolutely by integration by parts. This is the
gap about zero in the distribution $\sum_j u_j\cos(s\sqrt j)$.

\begin{theorem}\label{th:sampling}
Let $u$ be any bounded complex sequence. For any $a,d>0$ put
$r_n=\exp(-1/(4(a+dn)))$. Then
\[
       \beta(u)=\liminf_{n\to\infty}-(1-r_n)\log|F_u(r_n)|
               =\sigma(u)^2/4
\]
with extended real values allowed.
\end{theorem}

\begin{proof}
Define a complex linear functional on $C^3[0,1]$ by
\begin{equation}\label{eq:moment}
 D(g)=\sum_{j\ge0}u_j\int_{\RR}
              e^{-a s^2}g(e^{-d s^2})\cos(s\sqrt j)\,ds.
\end{equation}
The $L^1$ norms of the amplitude and its first three derivatives
are bounded by $C_{a,d}\|g\|_{C^3}$. Three integrations by parts bound
the $j$th integral for $j\ge1$ by $C_{a,d}j^{-3/2}\|g\|_{C^3}$.
Thus $D$ is continuous. Gaussian integration gives
\[
               m_n=D(x^n)=\sqrt{\pi/(a+dn)}\,F_u(r_n).
\]
Put $R=\limsup |m_n|^{1/n}\le1$. Since $n(1-r_n)\to1/(4d)$ and
$|F_u(r)|\le\|u\|_\infty/(1-r)$, the discrete lower limit equals
$-(4d)^{-1}\log R$ and is at least $\beta(u)\ge0$.

\smallskip
\noindent\emph{Support from the moments.}
For $z\notin[0,1]$ consider $C(z)=D((z-x)^{-1})$. It is holomorphic
by differentiation in $C^3$. On $|z|>1$ geometric expansion in $C^3$
gives $\sum_{n\ge0}m_n z^{-n-1}$. This series is holomorphic on
$|z|>R$ and agrees with $C$ there in either open half-plane.
If $g\in C^3_c((R,\infty))$ is extended by zero, then for $v>0$,
\[
  \int_{\RR}g(t)\frac{C(t-iv)-C(t+iv)}{2\pi i}\,dt
       =D\big((P_v*g)|_{[0,1]}\big),\qquad
  P_v(x)=\frac{v}{\pi(x^2+v^2)}.
\]
Continuity permits passage through the integral. The common analytic
continuation on a neighborhood of the support makes the left side
tend to zero. The convolution converges in $C^3$ by the approximate
identity property applied through three derivatives. Hence $D$ kills
every such $g$, including tests with arbitrary first three derivatives
and value at $1$ if $R<1$. The jump formula applies to complex
coefficients without any positivity requirement.

\smallskip
\noindent\emph{The full lower limit.}
For $R<q<1$ choose a smooth $\chi$ equal to $1$ near $[0,R]$ and zero
on $[q,1]$. For real $\lambda>4$, the restriction of
$(1-\chi)x^\lambda$ extends to a compactly supported $C^3$ function
in $(R,\infty)$ by continuation across $1$ and cutoff. It follows that
\[
  \sqrt{\pi/(a+d\lambda)}\left|F_u\big(e^{-1/(4(a+d\lambda))}\big)\right|
   = |D(\chi x^\lambda)| \le C_q(1+\lambda)^3 q^{\lambda-3}.
\]
These radii fill a terminal interval. Letting $q\downarrow R$ proves
$\beta(u)\ge-(4d)^{-1}\log R$. For $R=1$ nonnegativity suffices.

\smallskip
\noindent\emph{Cosine tests.}
Let $\eta$ be as in \eqref{eq:gap}, supported strictly inside
$(-2\sqrt{\beta(u)},2\sqrt{\beta(u)})$. For $0<x\le1$ set
\[
            g(x)=x^{-a/d}\eta\left(\sqrt{-(\log x)/d}\right).
\]
This vanishes near $[0,R]$ and is $C^3$ at $1$. Indeed evenness
leaves only even powers through degree seven at $s=0$, and the
remainder with its first three derivatives is $O(|s|^{8-k})$ at
derivative order $k$. Applying $(2s)^{-1}d/ds$ at most three times
to the remainder still gives a function tending to zero. Continue
$g$ past $1$ by a matching cubic with cutoff. Hence $D(g)=0$, which is
\eqref{eq:gap}. Conversely, for $0<s_0<s_1<\sigma(u)$ choose an even
smooth cutoff equal to one on $[-s_0,s_0]$ and supported in $(-s_1,s_1)$.
By \eqref{eq:gap} we may subtract its product with $e^{-(a+dn)s^2}$
from the amplitude defining $m_n$. The remaining amplitude and its
first three derivatives have $L^1$ norms bounded by
$C(1+n)^3e^{-dn s_0^2}$, by retaining the Gaussian $e^{-a s^2}$.
The same integrations by parts as for \eqref{eq:moment} give
$R\le e^{-d s_0^2}$. Let $s_0\uparrow\sigma(u)$.
\end{proof}

\section{The extremal series and its dual tests}

By taking first differences we have
\[
     (1-z)F_y(z)=\sum_{k\in\mathbb Z}(-1)^k z^{k^2}.
\]
Poisson summation for the Gaussian at half-integer frequencies gives
\begin{equation}\label{eq:theta}
 (1-e^{-t})F_y(e^{-t})
 =\sqrt{\pi/t}\sum_{k\in\mathbb Z}e^{-\pi^2(k-1/2)^2/t}
 =2\sqrt{\pi/t}\,e^{-A/t}\big(1+O(e^{-2\pi^2/t})\big)
\end{equation}
as $t\downarrow0$. In particular $\beta(y)=A$ and
$\sigma(y)=\pi$ by Theorem~\ref{th:sampling}.

For integers $l\ge1$ consider the even entire functions
\begin{equation}\label{eq:test}
 H_l(v)=\frac{\sin(\pi v)}{\pi v(1-v^2/l^2)}
       =\frac1{2\pi}\int_{-\pi}^{\pi}
             (1-(-1)^l\cos(ls))e^{isv}\,ds .
\end{equation}
Writing the cosine as two exponentials proves the formula, with
$H_l(0)=1$ and $H_l(l)=(-1)^{l+1}/2$. Their samples at $\sqrt j$
are absolutely summable by the cubic denominator.

\begin{lemma}\label{lem:trim}
Suppose $\|u\|_\infty\le1$, $0<\delta\le1/4$ and
$\sigma(u)\ge\pi-\delta$. For $l\ge1$, $l\delta\le1$, one has
\[
                 \left|\sum_{j\ge0}u_j H_l(\sqrt j)\right|
                         \le C l^2\delta
\]
with $C$ absolute. If $\sigma(u)\ge\pi$, every such sum vanishes.
\end{lemma}
\begin{proof}
Trim the density in \eqref{eq:test} by a smooth even cutoff equal to
one for $|s|\le\pi-3\delta$ and zero for $|s|\ge\pi-2\delta$, with
derivatives of order $k$ bounded by $C_k\delta^{-k}$. The resulting
transform has zero pairing with $u$ by \eqref{eq:gap}. The removed
density $D_l$, extended by zero past $\pm\pi$, has $L^1$ norm at most
$C l^2\delta^3$ and its third distributional derivative is a measure
of variation at most $C l^2$. Indeed the original density vanishes
to second order at both ends. In each strip of width $3\delta$
its derivatives of orders $0,1,2,3$ are bounded by
$C l^2\delta^{2-k}$ for $k=0,1,2,3$, using $l\delta\le1$ at order
three. The product rule gives the same estimates after multiplication
by the discarded cutoff. The only atoms come from jumps in the
second derivative at the two endpoints. Thus the transform of $D_l$
at $v$ has absolute value at most
$C l^2\min\{\delta^3,|v|^{-3}\}$. Summation at $v=\sqrt j$, split at
$j=\delta^{-2}$ and including zero, proves the estimate. For the
last assertion take $\delta\downarrow0$ with $l$ fixed.
\end{proof}

An inspection of the sign on $(l,l+1)$, together with $H_1(1)=1/2$,
gives $y_j H_1(\sqrt j)=-|H_1(\sqrt j)|$ for $j\ge1$. Lemma~\ref{lem:trim}
applied to $y$ therefore gives the exact normalization
\begin{equation}\label{eq:mass}
                   \sum_{j\ge1}|H_1(\sqrt j)|=1 .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Assume $u\in\mathcal U$ and $\sigma(u)\ge\pi-\delta$. Set
$e_j=1-y_j\Re u_j\ge0$. By \eqref{eq:mass} and Lemma~\ref{lem:trim},
\[
 \sum_{j\ge1}|H_1(\sqrt j)|e_j
            =\Re\sum_{j\ge0}u_j H_1(\sqrt j)\le C\delta .
\]
At every nonsquare $j\ge2$ the distance from $\sqrt j$ to the nearest
integer is at least $1/(3\sqrt j)$ by the difference of squares.
Thus $|H_1(\sqrt j)|\ge c j^{-2}$, giving $e_j\le C j^2\delta$ there
and also at $j=1$.

For $j=l^2$ with $l\ge2$ and $l\delta\le1$ take the real part of the
test for $u-y$ with $H_l$. Every other positive square drops out.
On nonsquares $i$,
\[
         \left|\frac{H_l(\sqrt i)}{H_1(\sqrt i)}\right|
            = l^2\left|\frac{1-i}{l^2-i}\right|\le l^4 .
\]
Since $|\Re(u_i-y_i)|=e_i$, it follows that
$e_{l^2}/2\le C l^2\delta+C l^4\delta$. For $l\delta>1$ the trivial
bound $e_{l^2}\le2$ suffices. Now $|u_j-y_j|^2\le2e_j$ proves
\eqref{eq:stab} by Theorem~\ref{th:sampling}. For signs any disagreement
has distance two. Finally, if $\beta(u)\ge A$ the estimate holds for
every $\delta$ under consideration, forcing $u=y$. This sequence has
rate exactly $A$ by \eqref{eq:theta}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:bias}]
In \eqref{eq:theta} put $t=-\log(1-\epsilon)$.
Then $1/t=1/\epsilon-1/2+O(\epsilon)$, proving \eqref{eq:bias}.
A finite scaled limsup would imply $\beta(u)\ge A$, so normalization
and Theorem~\ref{th:main} force a multiple of $y$. Its prefactor
diverges after removing just the exponential.
\end{proof}

\section*{Provenance and verification}
The square signs and the tests \eqref{eq:test} arose in a study of
high multiplicity at one for finite polynomials. The proof above
does not use an existence theorem for finite polynomials. The proofs are analytic and require no computations or
proof assistant. OpenAI Codex contributed extensively to the mathematics,
including the Gaussian argument, proof checking and writing. The manuscript
is primarily AI-generated and has not undergone human review.

\end{document}